\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\usepackage{tikz}
\hypersetup{pdftitle={Exact Quantum Instruments with Two Destructive Measurements},pdfauthor={Yangcheng Li},pdfdisplaydoctitle=true}
\title{\vspace{-1.5em}\bfseries Exact Quantum Instruments with\\Two Destructive Measurements}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle\thispagestyle{plain}\vspace{-1em}
\begin{abstract}
We study circuits in which a measurement consumes every register it touches and the output must be an untouched physical register. We allow arbitrary finite joint measurements, a prepared state independent of the input, and classical routing. Two successive measurements realize every finite quantum instrument exactly, even on inputs entangled with a reference. For each output dimension the resource state and the menu of second measurements are fixed. The first outcome determines which potential outputs the second measurement may consume. We characterize exact transmission by two linear marginal constraints on positive matrices. For $d\ge2$, let $N_2(d)$ count the fewest distinct output wires in a fixed bank that permits exact identity transmission of a consumed $d$-level input in two rounds. We prove $N_2(2)=7$, $N_2(d)\ge d^2+\lceil 2(d-1)/3\rceil$ and $\limsup_{d\to\infty} N_2(d)/d^2\le 7.94$. One measurement cannot transmit a nontrivial input exactly with finitely many ports.
\end{abstract}

\section{Introduction}
A laboratory receives an unknown quantum system. It may measure that system jointly with part of a prepared state, but must discard every measured register. It can direct an untouched register to the output without changing its state. If the desired channel is the identity, how much can a second measurement accomplish?

Standard teleportation uses a classical message to specify a correction on a fixed receiver system \cite{bennett}. In port-based teleportation (PBT), the receiver instead uses the message to select a port \cite{ih9,ih09}. The optimized deterministic protocol maximizes fidelity, while the probabilistic protocol maximizes the probability of exact transmission \cite{stud,optpbt9,christandl13}. Allowing another measurement on a fixed auxiliary alone would still leave all output ports untouched. The two measurements could then be combined into one joint POVM. Here the first outcome determines which ports cease to be possible outputs. Those ports can participate in the second measurement. For example, with two sets of ports, either set can be used to determine which member of the other set to return. This dependence of the measured registers on the first outcome is essential.

Gate teleportation \cite{gc}, one-way computation \cite{rb} and universality by projective measurements \cite{nielsen,leung} provide different ways to use a measurement record in a quantum computation. Here a measured register is lost even when the measurement is projective. We allow arbitrary joint POVMs and arbitrary entangled preparations. The returned register is in the prescribed basis, with no pending correction or postselection. Our cost counts adaptive rounds and possible output wires. It does not count elementary gates or impose a locality bound on a joint POVM. Efficient circuits for standard PBT measurements address a separate implementation problem \cite{wills,grinko}.

\paragraph{Comparison with related tasks.}
In probabilistic port-based teleportation, an exact output can be accompanied by a failure flag. The finite-port obstruction and optimized success probability are known \cite{ih09,pitalua,stud,christandl13}. We use the corresponding positive remainder in Lemma~\ref{lem:insert14}. The new step in Proposition~\ref{prop:block14} is to insert that remainder into a different conditional state while keeping its candidate marginal fixed. In the scheme of Kim and Jeong \cite{kim}, the receiver selects a port and applies a quantum correction. Here the second measurement acts exclusively on systems that cannot be selected in that branch.

Two-step PBT in the sense of Kopszak et al.~\cite{kopszak} reuses a shared resource for two successive inputs, following work on entanglement recycling \cite{recycle}. Multi-port protocols transmit several systems \cite{multi}. In our identity test there is only one input. After the first outcome no output has yet been chosen in general. A measurement on the complementary ports and auxiliary registers completes the same transmission. Port-based state preparation \cite{pbsp} assumes a classical description of the state. Here the input is unknown and its correlations with a reference must be preserved.

There is a related distinction in random entanglement distillation \cite{fortescue}, where the pair of recipients may depend on the protocol history. In our Bell test one endpoint is a fixed inaccessible reference. Its initial marginal with the entire port bank is a product. We require a perfect pair on every nonzero branch of a finite protocol.

Morimae's no-signalling argument \cite{morimae} compares computations on the same unmeasured output subsystem before classical communication. In our circuit the physical carrier of the output depends on both records. Averaging over the first outcome \emph{before the second measurement} gives a product of the reference with the full bank. After the second measurement there need no longer be a common surviving bank. The output after routing is a different marginal on different branches. Our claims concern the number of possible output wires and the number of destructive measurement rounds, with no spatial separation requirement.

\paragraph{Results and proof strategy.}
We first ask for a single channel, identity transmission with the input consumed. Lemma~\ref{lem:criterion14} characterizes this task and shows how to change the first measurement to implement an entire instrument. Its two constraints have distinct roles. The first makes the conditional states available from a fixed preparation. The second makes a Bell pair available on one surviving wire. A replacement of an antisymmetric block satisfies both constraints in every dimension. Theorem~\ref{thm:seven14} obtains the exact qubit optimum by resolving the constraints into spin sectors.

The scale $N\asymp d^2$ already appears in the single-round success probability $N/(N+d^2-1)$ \cite{stud,christandl13}. Zhang \cite{zhang} studies the joint limit of optimized deterministic PBT fidelity at fixed $N/d^2$. Our question is how many physical outputs suffice for \emph{exact} transmission in two rounds at each dimension. For large outputs we use a different construction. Two product bounds on a single state yield a protocol on two disjoint sets of ports. We reduce the search for the bounds to a finite inequality on partitions. A lattice distribution then gives the quadratic upper bound in Theorem~\ref{thm:ports16}. The lower bound in Theorem~\ref{thm:lower16} uses an inverse moment of the sum of Bell projectors and applies to arbitrary candidate sets.

\section{Model and exact implementation}\label{sec:finite14}
We use the standard Choi correspondence \cite{choi} with a normalized maximally entangled vector. General sequential quantum networks admit positive-operator descriptions with causal trace constraints \cite{comb}. Lemma~\ref{lem:criterion14} eliminates the auxiliary systems for the particular destructive measurement model below. Its second constraint specifies which untouched wires may carry a perfect output.

All Hilbert spaces are finite dimensional over $\mathbb C$. A quantum instrument is a finite list of completely positive maps whose sum preserves trace. A destructive positive operator-valued measure (POVM) with effects $M_i$ on a register $X$ returns label $i$ and leaves the subnormalized state $\Tr_X[(M_i\otimes I)\rho_{XY}]$ on the remaining registers $Y$. A round consists of one such joint measurement, possibly chosen using earlier labels. We allow preparation before receiving the input, classical processing, permutation of whole wires, and discarding. No gate on the selected wire is available. A port is a physical register of the specified output dimension that can be returned on at least one branch. Auxiliary registers that can never be returned do not count as ports.
\begin{theorem}[Two destructive measurements suffice]\label{thm:finite14}
Assume ordinary finite-dimensional complex state spaces with compatible tensor products on the allowed systems. Allow all state preparations and all finite destructive POVMs, with swaps, routing, discard and classical conditioning. Let $A,C$ have matrix sizes $a,d$. Every finite quantum instrument $(\Lambda_j:A\to C)_{j=1}^r$ is realized exactly by a finite circuit with at most two successive destructive measurements. The first measurement reports $j$ together with internal routing data. The second selects the surviving output. The circuit works on arbitrary reference inputs.

For $d\ge2$ a single prepared pure state and a finite menu of second measurements suffice for \emph{all} inputs and target instruments with this output system. Only the first POVM depends on the target. One may take
\begin{equation}\label{eq:cost14}
 n=(d^2-1)^2,\qquad N=n+d,\qquad L=\binom{N}{d},\qquad e=d^{N+1}.
\end{equation}
Here $N$ counts possible output ports, each a whole copy of $C$. At most $4N+2$ copies of $C$ suffice for the entire prepared state, including the ports. Upper bounds on the two outcome counts are $rLe^2$ and $d$, respectively. For a qubit output a different construction uses just seven possible output ports, with at most three second outcomes. Section~\ref{sec:order15} gives a quadratic port bound.
\end{theorem}

For $d=1$ the target instrument is a measurement with scalar output. For $d\ge2$ we first give a necessary and sufficient matrix criterion, then solve it in all dimensions. Section~\ref{sec:seven14} proves the sharp qubit port count. The result concerns the number of adaptive measurement rounds. It places no constant bound on joint measurement size or on the cost of implementing a POVM from some smaller gate set.

\subsection{Two marginal conditions characterize the protocol}\label{sec:certificate14}

Write $\tau_d=I_d/d$, $|\Phi_d\rangle=d^{-1/2}\sum_i|ii\rangle$, $\Phi_d=|\Phi_d\rangle\langle\Phi_d|$. Subscripts naming two registers specify where this normalized projector acts. A port is a fixed output-sized wire, with no new tensor factorization permitted. Let $O=O_1\cdots O_N$ be the bank of ports and let $R$ be a reference copy of $C$. For $S\subseteq[N]$ write $O_S=\bigotimes_{p\in S}O_p$ in label order.

Consider first transmission of the identity on a $d$-level input which is consumed by the first POVM. There is no bypass. An input-independent preparation supplies the bank and arbitrary finite auxiliaries. The first POVM acts on the input and a separate auxiliary. Given its result, the second POVM may consume any complementary bank wires and remaining auxiliaries. One untouched wire is selected as output. Any wire measured in the first round is unavailable in every branch and may instead be counted as an auxiliary. The set of wires left available for that choice is fixed before the second POVM. Unused systems are discarded. A deterministic choice without a second measurement is allowed.

\paragraph{Reduction to this form.}
Count the original physical wires, tracking permutations back to their sources. The budget is an upper bound on the number of distinct output wires over all histories. A parallel layer on disjoint registers is a single POVM. A classical random seed can be fixed in advance because a mixture giving the identity channel has the same rank-one Choi state for almost every seed. Equivalently, one may retain all random choices as labels. Given the first record, the support of the next destructive measurement is fixed before it produces an outcome. For a fixed random seed, the set $S$ may be taken to be the union of the possible outputs at this node. A wire in $S$ can be discarded on a later branch, and that discard can be delayed until after the choice. A joint measurement with a quantum output, or an operation that touches a register and conditionally returns it, is outside this model.

If the input is untouched until the second measurement, condition on the first record. This gives an input-independent resource followed by a one-round protocol. Each positive-probability record must itself implement the identity, by extremality, which is excluded for $d\ge2$ by Proposition~\ref{prop:depth14} below. If conditional fresh preparations are allowed, their partners may participate in the final measurement. For a finite tree, prepare the entire conditional resource for each first record in advance and keep its wires distinct. This preserves a budget that counts all such potential output wires across histories. Preparations supplying only auxiliaries can instead be absorbed into the second POVM. Throughout, the bank is fixed and no wire is reset or redefined.

\begin{lemma}[A finite semidefinite criterion and its implementation]\label{lem:criterion14}
The transmission above is possible if and only if there are positive operators $B_S$ on $RO$, indexed by nonempty subsets $S$ of the bank, a density operator $\Sigma$ on $O$, and positive $Z_{Sp}$ on $O_{S\setminus\{p\}}$ such that
\begin{align}
 \sum_S B_S&=\tau_d\otimes\Sigma, \label{eq:mean14}\\
 \Tr_{O_{\bar S}} B_S&=\sum_{p\in S}\Phi_{R O_p}\otimes Z_{Sp}
 \qquad\text{for every }S .\label{eq:local14}
\end{align}
One can restrict the allowed subsets by setting all other $B_S$ to zero. Given all state preparations and all finite destructive POVMs, any solution realizes \emph{every} instrument with output $C$ by changing just the first measurement. If $L$ subsets have nonzero weight and $e$ is an available auxiliary dimension at least $\max_S\operatorname{rank}B_S$, the first measurement needs at most $rLe^2$ labels and the second at most $\max_{B_S\ne0}|S|$.
\end{lemma}
\begin{proof}
\emph{Necessity.}
Feed one half of $\Phi_d$ into the transmitting circuit. Retain $R$ only for the calculation. Group the post-measurement states on $RO$ by the set $S$ of candidates that remain available for selection, tracing out all other auxiliaries. Before the second measurement their subnormalized sum is \eqref{eq:mean14} by locality and normalization of the first POVM. After the second measurement the average state on $RO_S$ in this group is unchanged. Every nonzero fine branch, routed to the output, has marginal proportional to $\Phi_d$ since the sum is rank one. A positive extension of a pure marginal factors. Summing the remaining factors for each selected $p$ gives \eqref{eq:local14}. The same argument allows independent classical randomization.

\emph{Realizing ensembles.}
We recall the elementary form of ensemble steering \cite{hjw14}. Given any purification of $\rho$ and positive $D_i$ summing to $\rho$, measure the purifying side with
\begin{equation}\label{eq:schmidt14}
 E_i=(\rho^{-1/2}D_i\rho^{-1/2})^{\mathsf T}
\end{equation}
in paired Schmidt bases on the support. The inverse is on the support. Extend to a POVM by adding its orthogonal complement to one effect. Direct contraction gives precisely the $D_i$, including mixed terms. This prescription specifies effects of a destructive measurement. It requires no physical inverse filter.

\emph{Keeping a purification for the second measurement.}
Choose an $e$-dimensional system $E$. For each nonzero $B_S$ take a subnormalized rank-one operator $\theta_S$ on $ROE$ with $\Tr_E\theta_S=B_S$. For the $e^2$ shifts and phases $U_t$ of an orthonormal basis of $E$, put $\theta_{St}=(I\otimes U_t)\theta_S(I\otimes U_t)^*$. Averaging over phases removes off-diagonal matrix units on $E$, and shifts average the diagonal. Thus
\begin{equation}\label{eq:twirl14}
 \frac1{e^2}\sum_{S,t}\theta_{St}=\tau_d\otimes\Sigma\otimes \tau_e .
\end{equation}
The label $t$ keeps each conditional pure. This is why we can steer a second time. The rotations in this identity are used only to calculate the POVMs.

Prepare a fixed purification $\Gamma_{OEF}$ of $\Sigma\otimes\tau_e$, taking $F$ to be a copy of $OE$. For identity transmission the test state $\Phi_{RA}\otimes\Gamma_{OEF}$ purifies the right side of \eqref{eq:twirl14} on $AF$. Apply \eqref{eq:schmidt14} on $AF$ to give $\theta_{St}/e^2$ on $ROE$. For each record $(S,t)$, the pure $\theta_{St}$ purifies the left side of \eqref{eq:local14} on $O_{\bar S}E$. A second use of \eqref{eq:schmidt14}, with the decomposition on its right, gives a POVM $M^{St}$ there with results $p\in S$. The output $O_p$ is perfectly entangled with $R$. These measurements are fixed without access to $R$.

\emph{Writing the target instrument into the first POVM.}
Let $Q_{St}$ denote the first POVM effects just constructed on $CF$, with $C$ the identity input. The Choi operator of each routed branch $(S,t,p)$ is $e^{-2}\Tr(Z_{Sp})\Phi_d$. By Choi injectivity the branch therefore transmits any input, including its reference, with this scalar weight. For an instrument with Kraus operators $K_{j\alpha}:A\to C$, use the following effects on $AF$:
\begin{equation}\label{eq:first14}
 Q'_{jSt}=\sum_\alpha (K_{j\alpha}^*\otimes I_F) Q_{St}(K_{j\alpha}\otimes I_F).
\end{equation}
These are positive and sum to the identity by completeness of both the POVM and the Kraus family. This formula specifies a single destructive measurement. It requires no physical implementation of the Kraus operators. By trace duality its contraction against the input and resource equals the contraction of $Q_{St}$ after formally applying $\Lambda_j$ to the input. The unchanged second measurement and routing thus give, for an arbitrary reference $R'$ and input $\rho$,
\begin{equation}\label{eq:branch14}
 e^{-2}\Tr(Z_{Sp})\,(\id_{R'}\otimes\Lambda_j)(\rho).
\end{equation}
Since $\sum_{S,p}\Tr Z_{Sp}=\sum_S\Tr B_S=1$, summing over $S,t,p$ gives the desired branch $j$. In particular its normalized-input Choi operator is $J_j=(\id\otimes\Lambda_j)(\Phi_a)$.

\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
 box/.style={draw=blue!52!black,fill=blue!4,rounded corners=2pt,align=center,inner sep=5pt,font=\small},
 txt/.style={font=\small,align=center},wire/.style={->,thick,draw=black!80},
 rec/.style={->,dashed,thick,draw=blue!65!black}]
\node[box,minimum height=1.0cm,minimum width=2.30cm] (prep) at (1.25,0) {Prepare $\Gamma$\\on $OEF$};
\node[box,minimum height=1.0cm,minimum width=2.8cm] (m1) at (5.15,1.22) {Measure $AF$\\target POVM};
\node[box,minimum height=1.0cm,minimum width=3.05cm] (m2) at (9.95,0) {Measure $O_{\bar S}E$\\POVM $M^{St}$};
\node[box,minimum height=1.0cm,minimum width=2.5cm] (out) at (13.4,-1.42) {Keep $O_p$\\discard the rest};
\draw[wire] (1.25,1.47) node[left,txt] {$A$} -- (3.75,1.47);
\draw[wire] (prep.north) |- (2.9,0.97) node[above,txt] {$F$} -- (3.75,0.97);
\draw[wire] (prep.east) -- node[below,txt] {$E$ and ports outside $S$} (m2.west);
\draw[wire] (prep.south) |- (5.3,-1.42) node[above,txt] {surviving ports $O_S$} -- (out.west);
\draw[rec] (m1.east) -| node[pos=.28,above,txt] {$(S,t)$} (m2.north);
\draw[rec] (m2.east) -| node[pos=.35,above,txt] {$p$} (out.north);
\draw[rec] (m1.north) -- ++(0,.42) -| (14.75,1.72) node[below,txt] {$j$};
\draw[wire] (out.east) -- (15.28,-1.42) node[right,txt] {$C$};
\end{tikzpicture}
\caption{Only the first measurement depends on the target. Dashed arrows carry classical data. The partition of the port bank into $O_S$ and $O_{\bar S}$ is made after the first result. No gate acts on the selected output.}\label{fig:circuit14}
\end{figure}

The criterion eliminates unbounded auxiliary dimensions from the feasibility problem at fixed $N$. In particular, whenever a solution exists, $E=C^{\otimes(N+1)}$ suffices. The test only concerns positive matrices and linear equalities. The physical construction uses just whole copies of an allowed system even when that system is itself composite.

\subsection{A positive remainder with a prescribed weight}

We need a product mean with a particular amount of room for a remainder. The coefficient and reduced resource state below are those of optimized probabilistic PBT \cite{stud}. For the coefficient see also \cite[Eq.~(3.8)]{christandl13}. To see the match of states, let $P_\lambda$ be a Schur--Weyl projector on $m$ ports, with unitary and permutation representation dimensions $h_d(\lambda)$ and $f_\lambda$. The calculation in Section~\ref{sec:spectrum} gives
\[
 \sigma_m=\frac1{b_m}\sum_{\lambda\vdash m,\ \ell(\lambda)\le d}
       \frac{h_d(\lambda)}{f_\lambda}P_\lambda ,
\]
where $\ell(\lambda)$ counts nonzero rows. This is the normalized marginal of the optimized resource. We give a direct proof of the order inequality, since its tensor structure is important in the next step. Optimality in the one-measurement problem is unnecessary here.

\begin{lemma}[An explicit insertion inequality]\label{lem:insert14}
For $m$ copies $H_i$ of $C$, introduce mathematical copies $D_i$ and let $\Pi_{\rm sym}^{(m)}$ project onto the symmetric subspace of the $m$ \emph{pairs} $H_iD_i$ of size $d^2$. Set
\[
 C_m=\Tr_{D_1\cdots D_m}\Pi_{\rm sym}^{(m)},\qquad
 b_m=\Tr C_m=\binom{m+d^2-1}{m},\qquad
 \sigma_m=C_m/b_m,\qquad C_0=b_0=1 .
\]
On $RH_1\cdots H_n$, writing $\hat i$ for omission of the indicated factor, one has
\begin{equation}\label{eq:insert14}
 Y=\frac1n\sum_{i=1}^n\Phi_{RH_i}\otimes\sigma_{n-1}^{H_{\hat i}},
 \qquad \tau_d\otimes\sigma_n\succeq\frac{n}{n+d^2-1}\,Y .
\end{equation}
\end{lemma}
\begin{proof}
The permutation expansion of the symmetric projector gives $C_m=(m!)^{-1}\sum_\pi d^{c(\pi)}U_\pi$ on the $H$ factors, where $c(\pi)$ counts cycles. The trace $b_m$ counts occupations of $d^2$ basis letters. Write $F_{ij}$ for the swap on the indicated $H$ factors and $C_{\hat i}$ for $C_{n-1}$ on the other factors tensored with $I_{H_i}$. Each permutation either fixes $i$ or inserts it next to one $j$ in a cycle. Only a fixed point adds a cycle. Thus
\begin{equation}\label{eq:recur14}
 n C_n=\left(dI+\sum_{j\ne i}F_{ij}\right)C_{\hat i}.
\end{equation}
Suppress identity factors on spectator registers and set
\[
 E_i=d\Phi_{RH_i},\qquad S_0=\sum_i E_i,\qquad D_0=\sum_i E_i C_{\hat i}.
\]
The two factors in each term of $D_0$ commute and are positive. Contraction in the computational basis gives $E_i^2=dE_i$ and $E_j E_i=F_{ij}E_i$ for $j\ne i$. Therefore
\[
 S_0D_0=\sum_i\left(dI+\sum_{j\ne i}F_{ij}\right)C_{\hat i} E_i
       =n(I_R\otimes C_n)S_0 .
\]
The operator $S_0$ commutes with $I_R\otimes C_n$ by permutation invariance. Each $E_i$ kills $\ker S_0$, so $D_0$ does too. Self-adjointness places its image in $\operatorname{supp}S_0$. Inverting only on that support gives
\[
 D_0=n(I_R\otimes C_n)\Pi_{\operatorname{supp} S_0}
       \preceq n(I_R\otimes C_n).
\]
Now $Y=D_0/(nd b_{n-1})$ and $b_{n-1}/b_n=n/(n+d^2-1)$. This proves \eqref{eq:insert14}.
\end{proof}

Take $n$ from \eqref{eq:cost14} and $q=d^{-2}$. The coefficient in \eqref{eq:insert14} equals $1-q$. Consequently
\begin{equation}\label{eq:rem14}
 \tau_d\otimes\sigma_n=(1-q)Y+qW,\qquad
 W=q^{-1}\big[\tau_d\otimes\sigma_n-(1-q)Y\big]
\end{equation}
defines a density operator with $W_R=Y_R=\tau_d$. In a single probabilistic readout this term could correspond to failure. Here the weight $q$ will match an orthogonal block in a larger state.

\subsection{Replacing an antisymmetric block}\label{sec:replace14}

Partition the $N$ ports provisionally into $P=(P_1,\ldots,P_d)$ and $H=(H_1,\ldots,H_n)$. For any ordered $d$ ports put
\[
 |\delta\rangle=\frac1{\sqrt{d!}}\sum_{\pi\in\mathfrak S_d}
 \operatorname{sgn}(\pi)|\pi(1)\cdots\pi(d)\rangle,\qquad
 \Delta=|\delta\rangle\langle\delta|,\qquad
 A_{\hat p}=\Tr_{P_p}\Delta_P .
\]
The projector is independent of the ordering. Let $\mathcal T$ denote averaging over permutations of the $N$ ports with $R$ fixed. We also use it on the ports alone.

\begin{proposition}[An exact pair of marginals in every dimension]\label{prop:block14}
With $q,Y,W$ as above, define on $RPH$
\begin{align}
 K&=\frac1{dn}\sum_{p=1}^d\sum_{i=1}^n
  \Phi_{RP_p}\otimes\Delta_{P_{\hat p}H_i}\otimes\sigma_{n-1}^{H_{\hat i}},
 \label{eq:K14}\\
 \omega&=K-q\Delta_P\otimes Y+q\Delta_P\otimes W .
 \label{eq:change14}
\end{align}
Then $\omega$ is a density operator satisfying
\begin{align}
 \Tr_H\omega&=\frac1d\sum_p\Phi_{RP_p}\otimes A_{\hat p},\label{eq:win14}\\
 \mathcal T(\omega)&=\tau_d\otimes\mathcal T(\Delta_P\otimes\sigma_n).\label{eq:cancel14}
\end{align}
\end{proposition}
\begin{proof}
\emph{Why the subtraction preserves positivity.}
The operator $K$ is invariant under the permutations within $P$ and within $H$. Since $\Delta_P$ is the signed permutation average on $P$, $K$ commutes with $\Delta_P\otimes I_{RH}$. Thus the corresponding compression is a full diagonal block of $K$. For each summand of \eqref{eq:K14},
\begin{equation}\label{eq:det14}
 {}_P\langle\delta|
 \big(|\Phi_d\rangle_{RP_p}|\delta\rangle_{P_{\hat p}H_i}\big)
 =\frac{\varepsilon_p}{d}|\Phi_d\rangle_{RH_i},\qquad
 |\varepsilon_p|=1 .
\end{equation}
Indeed, after moving $P_p$ to the last slot, the two determinant tensors contract on $d-1$ identical slots. For last indices $a,b$, the contraction is $\delta_{ab}(d-1)!/d!=\delta_{ab}/d$ up to the ordering sign. Squaring and averaging gives
\[
 (\Delta_P\otimes I)K(\Delta_P\otimes I)=q\Delta_P\otimes Y .
\]
Removing this entire block leaves a positive operator on the orthogonal complement. Inserting $q\Delta_P\otimes W$ gives a positive operator of trace one. This argument uses commutation. A compression of an arbitrary positive operator could not simply be subtracted.

\emph{Why the second measurement still succeeds.}
The two blocks have the same $RP$ marginal since $W_R=Y_R$. Tracing $H_i$ out of the determinant in \eqref{eq:K14} gives $A_{\hat p}$. Tracing the other $H$ ports removes the normalized background. This gives \eqref{eq:win14}.

\emph{Why the first measurement exists.}
Exchanging $P_p$ and $H_i$ in a summand of \eqref{eq:K14} gives $\Delta_P\otimes\Phi_{RH_i}\otimes\sigma_{n-1}^{H_{\hat i}}$. Hence $\mathcal T(K)=\mathcal T(\Delta_P\otimes Y)$. By \eqref{eq:rem14},
\[
 \mathcal T(\omega)
 =\mathcal T\!\left(\Delta_P\otimes\big[(1-q)Y+qW\big]\right)
 =\tau_d\otimes\mathcal T(\Delta_P\otimes\sigma_n).
\]
The replacement changes the permuted mean while preserving exactly the marginal needed on the candidate ports.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite14} for the general bound]
For each $d$-element subset $S$ of the $N$ ports, place $P$ on $S$ and $H$ on its complement in $\omega$, obtaining $\omega^S$. Both groups of ports separately have permutation symmetry. Thus the uniform average over these $L$ placements equals the full permutation average. Take $B_S=\omega^S/L$ on those subsets and zero elsewhere. Equations~\eqref{eq:cancel14} and \eqref{eq:win14} are precisely \eqref{eq:mean14} and \eqref{eq:local14}, with $Z_{Sp}=A_{\hat p}/(Ld)$ in the placed coordinates. Lemma~\ref{lem:criterion14} now gives the required finite circuit. Each fine record has Choi operator $J_j/(Le^2d)$, so there is no failure record. The bank has $N$ copies, $E$ uses $N+1$ and $F$ uses $2N+1$, totaling $4N+2$. The qubit refinement follows from Theorem~\ref{thm:seven14} below.
\end{proof}

The construction never implements the determinant projection, the permutation average, or the Weyl rotations as gates on data. They define matrices of the preparation and the two measurements. The actual resources and transitions are all shown in Figure~\ref{fig:circuit14}. In particular this protocol is outside a receiver model restricted to selecting a port after the sender's message.

\subsection{Depth and port lower bounds}\label{sec:lower14}

Define $N_2(d)$ as the minimum number of possible output wires for identity transmission in the two-measurement model of Section~\ref{sec:certificate14}. Auxiliary systems that can never be returned do not count. The bank is fixed before the input measurement. The input itself is consumed. No upper bound is imposed on auxiliary dimensions or the sizes of joint POVMs.

\begin{proposition}[One round fails and two rounds have a finite port cost]\label{prop:depth14}
For $d\ge2$,
\begin{equation}\label{eq:bounds14}
 d^2+1\ \le\ N_2(d)\ \le\ (d^2-1)^2+d .
\end{equation}
A single destructive measurement followed only by port choice cannot transmit the input exactly for any finite bank. On a single elementary wire, even allowing an input bypass, two measurement rounds are necessary and sufficient to realize a nonidentity unitary using the stated primitives.
\end{proposition}
\begin{proof}
Consider the positive operator $G=\sum_{i=1}^N\Phi_{RO_i}\otimes I_{\widehat i}$, with the identity on the other ports. Its mean in \eqref{eq:mean14} is $N/d^2$. In a normalized nonzero branch $B_S/\Tr B_S$ with $k=|S|$, the contribution from $S$ alone, by \eqref{eq:local14}, is
\begin{equation}\label{eq:score14}
 1+(k-1)/d^2 .
\end{equation}
Indeed the selected port contributes one and every other candidate sees $\tau_d$ on $R$ independently. The other terms are nonnegative. For $k=1$ the pure $R O_p$ marginal factors from the \emph{entire} remainder, so the full score is $1+(N-1)/d^2$. If $N\le d^2$, every nonzero branch therefore has score strictly larger than $N/d^2$, a contradiction. The upper bound is Theorem~\ref{thm:finite14}.

With only one measurement the set of wires available for final selection can always be taken to be the entire surviving bank. Equation~\eqref{eq:score14} at $k=N$ is strictly too large for every finite $N$. For a target unitary, conjugate all Choi projectors in the test by the same reference change of basis. The calculation is identical. Parallel destructive readouts on fixed disjoint wire sets can be grouped into one POVM. Any finitely many fresh output preparations conditional on a classical result can be placed in the bank in advance. A branch that prepares an independent output cannot contribute to a pure entangled Choi state. On an indivisible input wire an untouched bypass gives only the identity. Independent classical choices cannot help, since every positive-weight channel in a mixture equal to a unitary has the same rank-one normalized Choi state. The two-round upper bound now gives the depth assertion.
\end{proof}

There is a related programming obstruction \cite{nc14}. If all operations of a one-round processor were fixed and it transmitted a unitary exactly, changing the prepared state by a common rotation of all possible output wires would program every unitary. For pure programs $v,w$ a fixed isometric dilation must send $x\otimes v$ to $U_vx\otimes e_v$ with environment independent of $x$, by purity and linearity. Taking overlaps yields
\[
 \langle v,w\rangle I=\langle e_v,e_w\rangle U_v^*U_w .
\]
Distinct unitary channels therefore need orthogonal programs. Mixed programs can be purified in a fixed finite extension, giving the same obstruction. In Figure~\ref{fig:circuit14}, rotating the entire bank also changes what the second POVM sees on $O_{\bar S}$. The output rotation cannot be moved freely through that measurement. Moreover, the first POVM itself is allowed to vary with the desired instrument.

\section{The exact qubit cost is seven ports}\label{sec:seven14}

\begin{theorem}[Sharp two-round qubit port count]\label{thm:seven14}
In the bank model of Lemma~\ref{lem:criterion14}, $N_2(2)=7$. Seven ports also suffice for every qubit-output instrument, with the same prepared state and second measurements for all targets. Two or three wires remain candidates after the first record. The lower bound permits arbitrary second outcome counts and arbitrary finite extra systems that cannot be returned.
\end{theorem}

For this proof only, change the basis of $R$ to turn the Bell state into the singlet $\Psi^-$. This preserves the product mean. Use $\mathbf r$ for the reference spin, and $\mathbf P,\mathbf H$ for the total spins of the candidate set and its complement. Spin operators are in units $\hbar=1$, so a spin $j$ has squared spin $j(j+1)$. We use ordinary angular momentum addition and the decomposition of tensor powers of qubits under joint rotations and permutations \cite{schur14}. In particular, rotation and permutation invariance makes a state on qubits scalar within each total spin sector. With an additional spin $1/2$ separated from their permutations, the two coupled spins $j\pm1/2$ each occur once on the spin factor. There is no coherence between different $j$ because their permutation representations are inequivalent.

\begin{proof}
\emph{Six or fewer ports are impossible.}
In a normalized nonzero first branch write $\langle\cdot\rangle$ for expectation and $k=|S|$. In every term of \eqref{eq:local14} the selected pair is a singlet independent of the other candidates. Hence
\begin{equation}\label{eq:anticorr14}
 \langle\mathbf r\cdot\mathbf P\rangle=-3/4 .
\end{equation}
In the mean state $\langle\mathbf r\cdot(\mathbf P+\mathbf H)\rangle=0$ by \eqref{eq:mean14}, since $\mathbf P+\mathbf H$ sums all ports regardless of $S$. We show that $\langle\mathbf r\cdot\mathbf H\rangle<3/4$ in each branch when $N\le6$.

For $k=1$ purity of the singlet gives zero. For $k\ge4$ at most two other spins remain, and each pair product is bounded above by $1/4$.

For $k=2$, the two candidates have spin $\ell=0,1$ with probabilities $1/4,3/4$. Indeed the selected qubit is maximally mixed and independent of the other candidate after tracing $R$. The spin of $R P$ is always $s=1/2$ because one pair is a singlet. The observable $\mathbf r\cdot\mathbf H$ preserves $\ell$, so the two $\ell$ blocks may be considered separately. At $\ell=0$ use the bound $(N-2)/4\le1$. At $\ell=1$ the compression of $\mathbf r$ to $s=1/2$ is $-(\mathbf r+\mathbf P)/3$ by the spin projection formula below. The spin of $H$ is at most $2$, so $(\mathbf r+\mathbf P)\cdot\mathbf H\ge-3/2$ in this block. The weighted bound is $1/4+(3/4)(1/2)=5/8$.

For $k=3$ put $T=\mathbf r\cdot\mathbf H$ and $p=\Pr(\ell=3/2)$. The singlet decomposition forces $s\le1$ on $RP$. Support statements about $RP$ lift to the full state by positivity. Thus at $\ell=3/2$ only $s=1$ occurs. The spin projection formula below compresses $\mathbf r$ there to $-(\mathbf r+\mathbf P)/4$. Since $H$ has spin at most $3/2$, the coupled scalar product $(\mathbf r+\mathbf P)\cdot\mathbf H$ is at least $-5/2$ on this block. Consequently
\[
 \langle T\rangle\le(5/8)p+(3/4)(1-p)=3/4-p/8.
\]
Here $T$ preserves $\ell$, and no symmetry of the branch is assumed. If $p\ge1/16$ this gives $\langle T\rangle\le95/128$.

For smaller $p$ we explicitly allow coherence between $s=0$ and $s=1$. The eigenvalues of $\mathbf r\cdot\mathbf P$ at $(\ell,s)=(3/2,1),(1/2,1),(1/2,0)$ are $-5/4,1/4,-3/4$, respectively. Equation~\eqref{eq:anticorr14} therefore fixes the second weight at $p/2$ and the third at $1-3p/2$. The diagonal compression of $T$ to $s=0$ vanishes because a vector operator has zero compression to spin zero. Also $\|T\|\le5/4$ by spin addition. Applying Cauchy--Schwarz to the two $\ell=1/2$ components of a purification bounds both cross terms together, giving
\[
 \langle T\rangle
 \le \frac34\frac{3p}{2}+\frac52\sqrt{(p/2)(1-3p/2)}
 \le\frac9{128}+\frac5{2\sqrt{32}}<\frac{95}{128}.
\]
Thus for all $k$ and $N\le6$ every admissible normalized first branch satisfies
\[
 \langle\mathbf r\cdot(\mathbf P+\mathbf H)\rangle\le-1/128 .
\]
Its average cannot vanish. This bound concerns exact candidate marginals and does not assert a channel-error bound for approximate protocols.

\emph{A rational seven-port solution.}
For a chosen subset of $k$ candidates put $P=O_S$, $H=O_{\bar S}$. Couple the $P$ spin $\ell$ to the reference to get spin $s$, then couple to the $H$ spin $h$ to get total spin $t$. Let $\rho_{k\ell hst}$ be the unit-trace projector onto the joint eigenspace of
\[
 \mathbf P^2,\qquad \mathbf H^2,\qquad
 (\mathbf r+\mathbf P)^2,\qquad
 (\mathbf r+\mathbf P+\mathbf H)^2
\]
with these spin values, including all multiplicities. The four operators commute. Use Table~\ref{tab:seven14}. For each $S$ of size $k=2$ or $3$ set
\begin{equation}\label{eq:seven14}
 B_S=\frac{1}{636\,\binom{7}{k}}\sum_{\text{rows of size }k} m\,\rho_{k\ell hst}
\end{equation}
and set other $B_S$ to zero. Positivity is immediate and $\sum m=636$.

\begin{table}[htbp]
\centering
\caption{Six normalized spin projectors for seven ports. The last two columns split each row's mass $m$ according to the spin $J$ of all seven ports, before division by $636$. At $t=0$ only the second column of the split occurs.}\label{tab:seven14}
\smallskip
\begin{tabular}{@{}cccccrrrr@{}}
\toprule
$k$ & $\ell$ & $h$ & $s$ & $t$ & rank & $m$ & $J=t-\tfrac12$ & $J=t+\tfrac12$\\
\midrule
2 & $0$       & $3/2$ & $1/2$ & 2 &20& 40&40&0\\
2 & $0$       & $5/2$ & $1/2$ & 3 & 7& 35&35&0\\
2 & $1$       & $5/2$ & $1/2$ & 2 & 5&225&120&105\\
\addlinespace[2pt]
3 & $1/2$ & $2$ & $1$ &3 &14&112&112&0\\
3 & $3/2$ & $1$ & $1$ &0 &3&32&0&32\\
3 & $3/2$ & $2$ & $1$ &1 &3&192&96&96\\
\bottomrule
\end{tabular}
\end{table}

One can also compute the mass in each $J$ column directly by changing the order of coupling the three spins. The squared overlap, multiplied by the row mass, is
\[
 m(2s+1)(2J+1)
 \begin{Bmatrix}1/2&\ell&s\\ h&t&J\end{Bmatrix}^{\!2}
\]
in Wigner's $6j$ notation \cite{wigner}, with zero weight for inadmissible spins. The calculation below uses scalar products alone.

\emph{Checking the candidate marginal.}
Let $\pi^{\rm sym}_b$ be the trace-one symmetric projector on $b$ qubits. We claim that the normalized marginal on $RP$ is
\begin{equation}\label{eq:qtarget14}
 \frac1k\sum_{p\in S}\Psi^-_{RO_p}\otimes
 \pi^{\rm sym}_{k-1,O_{S\setminus\{p\}}}.
\end{equation}
Both sides are invariant under joint rotations and candidate permutations. Both have $s=(k-1)/2$. Thus only the probabilities of the two possible $\ell=s\pm1/2$ need to agree. On the right, tracing $R$ leaves the chosen port maximally mixed and the other $k-1$ in their normalized spin-$s$ projector. Addition of spins $1/2$ and $s$ gives probabilities $(2\ell+1)/[2(2s+1)]$. The table gives $75:225=1:3$ for $k=2$ and $112:224=1:2$ for $k=3$, as required. This verifies \eqref{eq:local14} in the singlet basis.

\emph{Checking the product mean.}
The sum of \eqref{eq:seven14} is invariant under all port permutations and joint rotations. Conditional on each port spin $J$, the product with the mixed reference is therefore equivalent to weights in the ratio
\begin{equation}\label{eq:ratio14}
 \Pr(t=J+1/2,J):\Pr(t=J-1/2,J)=(J+1):J ,
\end{equation}
by the dimensions of the two total spin spaces. Reading the last columns for $J=1/2,3/2,5/2$ gives respectively
\[
 96:32=3:1,\qquad 160:96=5:3,\qquad 147:105=7:5 .
\]
There is no mass at $J=7/2$. This proves \eqref{eq:mean14}.

For completeness, the split in the table follows from two scalar products. Set $c(x)=x(x+1)$ and $\mathbf S=\mathbf r+\mathbf P$. On a fixed $(\ell,s)$ block the compression of $\mathbf r$ is $\alpha\mathbf S$, where
\[
 \alpha=\frac{c(s)+3/4-c(\ell)}{2c(s)} .
\]
Indeed the vector representation occurs once in the operators on spin $s>0$ by addition of $s$ to its dual. The reference operator acts trivially on the permutation multiplicity. Taking the dot product with $\mathbf S$ fixes the coefficient. Thus in a row of the table
\[
 x=\langle\mathbf r\cdot(\mathbf P+\mathbf H)\rangle
   =\frac{c(s)-3/4-c(\ell)}2+
     \alpha\,\frac{c(t)-c(s)-c(h)}2 .
\]
For $t>0$ the eigenvalues for $J=t-1/2,t+1/2$ are $(2t-1)/4$ and $-(2t+3)/4$. Accordingly the first mass is $m(4x+2t+3)/(4t+2)$ and the other is its complement. This includes zero first mass at $t=0$.

Undoing the reference basis convention gives a solution in the $\Phi_2$ convention. The sums of the projector ranks in the two groups are $32$ and $20$. We can take $e=32$, $L=\binom72+\binom73=56$, and a $12$-qubit $F$ copying $OE$. Lemma~\ref{lem:criterion14} therefore gives a $24$-qubit resource including the seven output ports and at most $56\cdot32^2 r$ first labels for $r$ outcomes. The second readout uses at most three labels. This resource minimizes the port count. The first outcome count need not be minimal.
\end{proof}

\paragraph{Independent matrix check.}
The spin certificate can be verified over the rationals without constructing Clebsch--Gordan vectors. For a set $X$ of $b$ qubits form
\[
 4\mathbf J_X^2=b(4-b)I+4\sum_{i<j\in X}F_{ij},\qquad
 \Pi_X(j)=\prod_{\substack{j'\ne j\\j'\ {\rm allowed}}}
 \frac{\mathbf J_X^2-c(j')I}{c(j)-c(j')},
\]
where the allowed spins run from $b/2$ down by ones to $0$ or $1/2$. Multiply the four projectors in the order above and divide by their joint trace. Using $256\times256$ integer matrices with a common denominator for each intermediate operator, we checked symmetry and idempotence before normalization, both marginals in \eqref{eq:qtarget14}, and the mean over all $56$ subsets. For $B=\sum_S B_S$, the matrix $267120 B$ has integer entries and $2B=I_R\otimes\Tr_R B$ holds entry by entry. These finite identities give a separate check on the table. The single-file \LaTeX{} source includes the integer verification script after the end of the document.
\section{The quadratic order of the two-round port cost}\label{sec:order15}

Two disjoint sets of candidates suffice to attain the quadratic order suggested by the score bound. The first measurement chooses which set to preserve. The second consumes the opposite set and selects a port from the preserved one. The proof has two parts. A pair of operator bounds on one set gives an exact protocol on two sets. We then choose the background of a Bell insertion so that the difference between the bounds has sufficiently small trace. The asymptotic estimate concerns the number of ports only. At every size passing the trace test, transmission is exact.
\subsection{Two disjoint sets from a trace bound}

Call a state $Y$ on $R A$, with $A$ a set of $k$ ports, selectable if it has the form on the right of \eqref{eq:local14} for this set. We will write $\tau=\tau_d$ for the mixed reference.

\begin{lemma}[Two sets of candidates]\label{lem:bank15}
Suppose $Y$ is selectable and there are positive operators $L,U$ on $A$ satisfying
\begin{equation}\label{eq:sandwich15}
 \tau\otimes L\preceq Y\preceq\tau\otimes U,\qquad \Tr(U-L)\le1 .
\end{equation}
Then $N_2(d)\le 2k$, using only $A$ and a disjoint copy $B$ as possible candidate sets.
\end{lemma}
\begin{proof}
Put $\epsilon=\Tr U-1$. The trace condition gives $0\le\epsilon\le\Tr L$. Choose $0\preceq L'\preceq L$ of trace $\epsilon$ by scaling $L$ when $\Tr L>0$ and taking zero otherwise. Choose a density operator $G$ such that $L'=\epsilon G$, arbitrary when $\epsilon=0$. Define
\[
 E_A=(Y_{RA}-\tau\otimes L'_A)\otimes G_B
        +G_A\otimes(\tau\otimes U_B-Y_{RB})
\]
with the registers ordered by their names, and let $E_B$ be its image under interchange of $A$ and $B$. Both terms are positive. Tracing out $B$ in $E_A$ restores the subtracted term because $\Tr_B Y_{RB}=\tau$ and hence $\Tr_B(\tau\otimes U_B-Y_{RB})=\epsilon\tau$. Thus $\Tr_B E_A=Y_{RA}$ and likewise $\Tr_A E_B=Y_{RB}$. In the sum the two copies of $Y$ cancel, giving
\[
 \frac{E_A+E_B}{2}=\tau\otimes
 \frac{(U-L')_A\otimes G_B+G_A\otimes (U-L')_B}{2}.
\]
The last factor is a state. Use $E_A/2$ and $E_B/2$ as the two nonzero operators of Lemma~\ref{lem:criterion14}.
\end{proof}

\subsection{Spectrum of the Bell sum}\label{sec:spectrum}
For a partition $\lambda$ of $k$ with at most $d$ rows, pad by zeros and put
\[
 l_i=\lambda_i+d-i,\qquad
 h_d(\lambda)=\prod_{i<j\le d}\frac{l_i-l_j}{j-i}.
\]
Here $h_d$ is the dimension of the corresponding irreducible representation of $U(d)$. Write $P_\lambda$ for the Schur--Weyl sector projector on the $k$ ports \cite{fh15,schur14}. Recall $C_k$ from Lemma~\ref{lem:insert14}. The symmetric subspace of $k$ pairs consists of simultaneous permutation invariants. In the two Schur--Weyl decompositions, identical symmetric-group types pair with multiplicity one, by self-duality and Schur's lemma. Consequently $\Tr(P_\lambda C_k)=h_d(\lambda)^2$. Invariance under both permutations and collective unitaries makes $C_k$ scalar and strictly positive on every sector.

The following is the spectrum of the PBT operator, in a normalization for which a Bell summand is $d\Phi$ \cite{stud,frob}. The eigenvalue for a removable box in row $i$ equals $d$ plus its column index minus its row index. We include a Casimir derivation because the zero eigenspace enters both the partition criterion and the inverse-moment bound.

\begin{lemma}[Bell spectrum]\label{prop:finite15}
On the port sector $\lambda$, with the reference carrying the dual representation, $S=d\sum_i\Phi_{RA_i}$ acts on each total weight $\lambda-e_i$ by $l_i$. Here $e_i$ denotes a coordinate vector, and all dominant removals are included, even a last entry $-1$.
\end{lemma}
\begin{proof}
We give the eigenvalue calculation to fix the reference convention. On the port sector of highest weight $\lambda$, coupling to the dual defining representation on $R$ gives weights $\lambda-e_i$ whenever this sequence is dominant, including the possible last entry $-1$. This follows directly by multiplying the alternant numerator in the Weyl character formula by $\sum_j z_j^{-1}$. Lowering one exponent by one and summing over its positions gives that product, and repeated exponents give zero. For matrix units $M_{ab}$ the quadratic Casimir $\sum_{a,b}M_{ab}M_{ba}$ acts at highest weight $\nu$ by
\[
 c(\nu)=\sum_i \nu_i(\nu_i+d+1-2i).
\]
Indeed, commuting the raising operators to the right on a highest weight vector gives the off-diagonal contribution $\sum_{i<j}(\nu_i-\nu_j)$. On the dual reference the generators are $-M_{ba}$ in place of $M_{ab}$, so the cross term of the coupled Casimir is $-2S$ by expansion of $d\Phi$. The dual reference has Casimir $d$. Hence the eigenvalue of $S$ on the indicated summand is
\[
 \frac{c(\lambda)+d-c(\lambda-e_i)}{2}=\lambda_i+d-i=l_i.
\]

\end{proof}

\paragraph{A binomial test in small dimension.}
Use the selectable state $Y$ of Lemma~\ref{lem:insert14} with $n=k$. The support identity in its proof gives
\[
 Y=(\tau\otimes C_k)\Pi_{\operatorname{supp}S}/b_{k-1}.
\]
For the upper bound take $U=C_k/b_{k-1}$. For $L$ retain only its sectors with $\lambda_d\ge1$, on which Lemma~\ref{prop:finite15} gives $\Pi_{\operatorname{supp}S}=I$. All sectors with $\lambda_d\ge1$ contribute equally to the two bounds. Their total weight under $\sigma_k$ is $b_{k-d}/b_k$ for $k\ge d$, since deleting a column of height $d$ preserves $h_d$ and the weights are $h_d(\lambda)^2/b_k$. Thus $\Tr(U-L)=(b_k-b_{k-d})/b_{k-1}$. Lemma~\ref{lem:bank15} gives the sufficient condition
\[
 b_{k-d}\ge b_k-b_{k-1},\qquad
 \binom{k-d+d^2-1}{d^2-1}\ge\binom{k+d^2-2}{d^2-2}.
\]
At $d=3,k=18$ this reads $490314\ge480700$, giving $N_2(3)\le36$. At $d=4,k=41$ it gives $N_2(4)\le82$. The general construction in \eqref{eq:cost14} uses $67$ and $229$ ports respectively.
\subsection{Optimizing the two product bounds}\label{sec:cuts16}

The choice of background in the insertion can be optimized by varying its weight in each permutation sector. This leads to a finite test involving sets of partitions and yields a quadratic upper bound.

\begin{theorem}[Quadratic port cost]\label{thm:ports16}
For all sufficiently large $d$, two disjoint sets of at most $\lfloor 3.97d^2\rfloor$ ports each suffice in Lemma~\ref{lem:criterion14}. In particular
\[
 \limsup_{d\to\infty} N_2(d)/d^2\le 7.94 .
\]
The realization at each such dimension is exact.
\end{theorem}

Write $H_\lambda=h_d(\lambda)^2$ and sum only over partitions with at most $d$ rows. For $\lambda\vdash k$ let $D(\lambda)$ be the set of all weakly decreasing $\lambda-e_i$, allowing a last entry $-1$. Give such a nonpartition value zero under any function on partitions. For a set $F$ of partitions of $k-1$, let $\partial F$ consist of the $\lambda\vdash k$ for which $D(\lambda)$ meets both $F$ and its complement, counting nonpartitions in the complement.

\begin{proposition}[An exact test for the product bounds]\label{prop:cut16}
There exists a selectable state on $k$ ports satisfying \eqref{eq:sandwich15} for some $L,U$ if and only if a nonempty $F$ as above satisfies
\[
 \sum_{\lambda\in\partial F} H_\lambda\le\sum_{\mu\in F}H_\mu .
\]
This characterizes the hypothesis of Lemma~\ref{lem:bank15}, with no claim of necessity for a general two-round circuit.
\end{proposition}
\begin{proof}
Average the three operators in \eqref{eq:sandwich15} over port permutations and collective unitaries, acting by the dual on $R$. The selectable state remains selectable. In its uniform insertion formula the spectator background is now invariant under all its permutations and collective unitaries. Consequently, up to normalization it has the form
\[
 C_{k-1}\sum_{\mu\vdash k-1} f(\mu)P_\mu,\qquad
 f\ge0,\qquad Z_{k-1}=\sum_{\mu\vdash k-1}H_\mu f(\mu)>0 .
\]
Here $C_m$ is from Lemma~\ref{lem:insert14}, scalar and strictly positive in each sector with trace $H_\mu$ there by Section~\ref{sec:spectrum}. The constant $Z_{k-1}$ normalizes the background.

On port shape $\lambda$ and total weight $\nu\in D(\lambda)$ the resulting insertion equals $\tau\otimes C_k$ multiplied by $f(\nu)/Z_{k-1}$. Indeed for $f=1$ on partitions the support-projection identity of Lemma~\ref{lem:insert14} before normalization gives precisely $\tau\otimes C_k$ on the positive insertion spectrum. The excluded zero eigenvalue occurs exactly at the nonpartition weight by Lemma~\ref{prop:finite15}. In each insertion the Bell pair carries the trivial representation, so projecting the spectators onto $\mu$ keeps exactly the total weight $\mu$. This proves the multiplier formula.

Both product bounds are scalar relative to $\tau\otimes C_k$ on each port sector. Taking the maximum and minimum multipliers there makes their trace difference as small as possible. The condition is therefore
\begin{equation}\label{eq:cut16}
 \sum_{\lambda\vdash k} H_\lambda
 \left(\max_{\nu\in D(\lambda)} f(\nu)-\min_{\nu\in D(\lambda)} f(\nu)\right)
 \le Z_{k-1}.
\end{equation}
Both sides are integrals of their counterparts for the level sets $F_t=\{\mu:f(\mu)>t\}$, $t\ge0$. Since there are only finitely many levels, some nonempty level set works. Conversely take $f=\mathbf 1_F$.
\end{proof}

\paragraph{An integer algorithm and small banks.}
The test reduces to a maximum-weight closure problem and hence to a directed minimum cut \cite{picard}. Give each $\mu$ a binary variable $s_\mu$, fixing it to zero for nonpartitions. Give each $\lambda$ two binary variables $a_\lambda,b_\lambda$. Impose $a_\lambda\le s_\mu\le b_\lambda$ for all $\mu\in D(\lambda)$. Maximize
\[
 \sum_\mu H_\mu s_\mu-\sum_\lambda H_\lambda(b_\lambda-a_\lambda).
\]
At fixed $s$ this gives the required difference of the two weights. Multiply the objective by one more than the number of partitions at level $k-1$, then add $\sum s_\mu$ to resolve ties in favor of nonempty sets. The test passes exactly when this optimum is positive. To see the cut reduction, represent value one by membership on the source side. Connect the source to positive-weight vertices and negative-weight vertices to the sink, with capacities the absolute weights. Enforce each inequality by an arc from its left variable to its right with capacity larger than the sum of the absolute weights, using the sink for a fixed zero. The cut cost is the sum of positive weights minus the objective.

In fact for $(d,k)=(4,38)$ and $(5,67)$ take all $\mu\vdash k-1$ with $\mu_{d-1}+\mu_d\ge d-1$. Direct summation of the Weyl products gives
\[
\begin{array}{c|rr|rr}
d & |F| & |\partial F| & \sum_{\partial F}H_\lambda & \sum_F H_\mu \\ \hline
4 &441&101 &2749170944096&2753631072800\\
5 &8112&1786 &1349642827867677984600&1359191647871623620400
\end{array}
\]
Thus $N_2(4)\le76$ and $N_2(5)\le134$.

\subsection{A lattice construction for the quadratic bound}
\paragraph{Choosing weights simultaneously at all sizes.}
Put $l_i=\lambda_i+d-i$. We seek a positive function $v$ on the integers for which
\begin{equation}\label{eq:shift16}
 0<L_*\le v(l-1)/v(l)\le U_*,\qquad U_*-L_*<1
\end{equation}
with constants independent of $d$. Take $f(\lambda)=\prod_i v(l_i)$ on partitions of every size. Suppose the probability law proportional to $H_\lambda f(\lambda)$ over all partitions exists and satisfies
\begin{equation}\label{eq:goal16}
 \Pr(l_d>0,\ |\lambda|<\lfloor 3.97d^2\rfloor)\longrightarrow 1 .
\end{equation}
Then \eqref{eq:cut16} holds for some $1\le k\le\lfloor3.97d^2\rfloor$. Indeed, sum the two sides over this range and divide by the total mass over all sizes. The right side tends to one. By \eqref{eq:shift16} the left side is at most $U_*-L_*+L_*\Pr(l_d=0)$, since the only missing lower multiplier is at the nonpartition weight. This proves the assertion for large $d$. Thus no estimate conditional on a prescribed partition size is needed.

\paragraph{A lattice weight.}
Use the following parameters, with all terminating decimals exact,
\[
 \alpha=0.208,\quad \phi=2.384,\quad \gamma=0.002,\quad
 B=\lceil\gamma d\rceil,\quad M=\lceil 1.918d\rceil .
\]
Set $x_l=\alpha(l-M)$ and
\[
 w(x)=\frac{(2\sin\phi)^{2B}}{2\pi\Gamma(2B)}
       e^{(2\phi-\pi)x}|\Gamma(B+ix)|^2,\qquad v(l)=\alpha w(x_l).
\]
The two tails decay exponentially at each $d$. The logarithmic derivative of the gamma factor $|\Gamma(B+ix)|^2$ is $-\sum_{n=B}^\infty 2x/(n^2+x^2)$ by Euler's product. Its absolute value is at most $\pi$ by comparison with the integral from zero to infinity. Thus \eqref{eq:shift16} holds with
\[
 L_*=e^{-2\alpha\phi},\qquad U_*=e^{2\alpha(\pi-\phi)},\qquad
 U_*-L_*<0.9996 .
\]

\paragraph{Comparing discrete and continuous polynomial norms.}
For $m=\lceil\sqrt d\rceil$ and every polynomial $p$ of degree at most $d+m$, we claim, uniformly in $p$, that
\begin{equation}\label{eq:quad16}
 \sum_{l\in\mathbb Z}v(l)|p(x_l)|^2
   =(1+O(e^{-c d}))\int_{\mathbb R}w(x)|p(x)|^2\,dx
\end{equation}
for some $c>0$. We give details since replacing an integral by lattice samples at growing degree can change the limiting extreme rows.

Use the Meixner--Pollaczek generating function \cite[\S\S18.22--18.23]{dlmf16}. For $A_t=1-e^{i\phi}t$ and $B_t=1-e^{-i\phi}t$ write
\[
 G(t,x)=A_t^{-B+ix}B_t^{-B-ix}
       =\sum_{j\ge0}\sqrt{(2B)_j/j!}\,p_j(x)t^j .
\]
With $\delta=\phi-\pi/2$, its product transform near $t=s=0$ is
\begin{equation}\label{eq:fourier16}
 \int_{\mathbb R} e^{iux}w(x)G(t,x)G(s,x)\,dx
 =\left(\frac{2\sin\phi}
 {e^{u/2-i\delta}A_t A_s+e^{-u/2+i\delta}B_t B_s}\right)^{2B}.
\end{equation}
Indeed, the Fourier transform with kernel $e^{iux}$ of $|\Gamma(B+ix)|^2$ is $2\pi\Gamma(2B)(2\cosh(u/2))^{-2B}$ by Fourier inversion of Euler's beta integral after the substitution $y=e^u$. Continue to $|\operatorname{Im}u|<\pi$ and substitute the extra exponentials. At $u=0$ the right side of \eqref{eq:fourier16} is $(1-ts)^{-2B}$, giving orthonormality.

For the coefficient identity it suffices to integrate near the origin. Choose logarithms vanishing at $t=s=0$. Since $|2\delta|<\pi$, for sufficiently small $s,t$ the additional exponential factors leave a strictly positive decay rate on both tails. For each fixed integer $B$, the identity
\[
 |\Gamma(B+ix)|^2=\frac{\pi x}{\sinh(\pi x)}
 \prod_{j=1}^{B-1}(j^2+x^2)
\]
with the continuous value at zero gives an integrable majorant there and shows that $w$ times a polynomial is Schwartz. The integral need not converge on the larger bidisc used next. Only the analytic continuation of the right side of \eqref{eq:fourier16} is used to bound its Taylor coefficients.

For a nonzero integer $n$ set $u=2\pi n/\alpha$, $q=e^{-\pi/\alpha}$ and $r=0.995$. On $|s|,|t|\le r$ the denominator in \eqref{eq:fourier16} has modulus at least
$q^{-|n|}[(1-r)^2-q^{2|n|}(1+r)^2]$ by the reverse triangle inequality. The right side is therefore analytic throughout that bidisc and bounded by $(0.023 q^{|n|-1})^{2B}$, using $2q/[(1-r)^2-q^2(1+r)^2]<0.023$. Cauchy's coefficient bound gives
\[
 \left|\int e^{iux}w(x)p_j(x)p_h(x)\,dx\right|
 \le r^{-2(d+m)}(0.023 q^{|n|-1})^{2B},
 \qquad j,h\le d+m .
\]
Here the generating-function coefficients multiplying $p_j$ are at least one. Since $-2\log r+2\gamma\log(0.023)<-0.005$, summing over $n\ne0$ costs exponentially little. Poisson summation for the rapidly decreasing functions $w p_j p_h$ now bounds each entry of the sampled Gram matrix minus the identity. Its order is $O(d)$, proving \eqref{eq:quad16} in operator norm.

Explicitly, if $G_d$ is the sampled Gram matrix through degree $d+m$, the integer shift $M$ leaves the sampling lattice unchanged and
\[
 \|G_d-I\|\le
 \frac{2(d+m+1)r^{-2(d+m)}(0.023)^{2B}}{1-q^{2B}}
 \le \exp\{-0.005d+O(\sqrt d+\log d)\}.
\]
No uniformity in $B$ of the preceding integrable majorant is needed. The displayed coefficient bound supplies the uniform estimate after Poisson summation at each fixed $d$.

\paragraph{The least position and the total size.}
We use the standard determinant identities for orthogonal polynomial ensembles \cite{johansson,konig}. The weight and its lattice comparison above are chosen for the shift constraint \eqref{eq:shift16}. First allow arbitrary strictly decreasing integers $l_1>\cdots>l_d$ with law proportional to
$\prod_{i<j}(l_i-l_j)^2\prod_i v(l_i)$. Conditioning on $l_d\ge0$ gives the desired partition law. Write $y=x/(\alpha d)$ and let $J$ be multiplication by $y$ compressed to $p_0,\ldots,p_{d+m-1}$ in the continuous norm. Differentiating $G$ gives diagonal and upper off-diagonal entries
\[
 b_j=-\frac{(j+B)\cos\phi}{\alpha d\sin\phi},
 \qquad a_j=\frac{\sqrt{(j+1)(j+2B)}}{2\alpha d\sin\phi}.
\]
The spectrum of $J$ lies in $[z-h-o(1),z+h+o(1)]$, where
\[
 z=-\frac{(1+\gamma)\cos\phi}{\alpha\sin\phi},\qquad
 h=\frac{\sqrt{1+2\gamma}}{\alpha\sin\phi}.
\]
For $t=j/d$ the row bounds $b_j\pm2a_j$ differ uniformly by $o(1)$ from
\[
 \frac{-(t+\gamma)\cos\phi\pm\sqrt{t(t+2\gamma)}}{\alpha\sin\phi}.
\]
The lower expression decreases and the upper increases. Indeed $(t+\gamma)/\sqrt{t(t+2\gamma)}>1$ for $t>0$. The Gershgorin radii are bounded by $2a_j$ since the $a_j$ increase, including at the truncated edge. The largest $j/d$ tends to one.

For clarity, let $K$ denote the orthogonal projection in the sampled $L^2$ space onto the polynomials of degree below $d$. For multiplication by a real polynomial $g$ one has
\[
 \mathbb E\sum_i g(x_{l_i})=\Tr(KgK),\quad
 \operatorname{Var}\sum_i g(x_{l_i})=\Tr(Kg^2K)-\Tr((KgK)^2).
\]
Expanding the squared Vandermonde in any sampled orthonormal basis $u_j$ of this subspace gives $\mathbb E\prod_i(1+t g(x_{l_i}))=\det[\delta_{jh}+t\langle u_j,g u_h\rangle]$ by multilinearity. The coefficients of degrees one and two give these formulas.

For $g=(y-z)^{2m}$ the first trace is at most $(1+o(1))d(h+o(1))^{2m}$. Indeed each sampled unit vector of degree below $d$ has continuous norm $1+o(1)$ by \eqref{eq:quad16}. The first $m$ multiplications by $y-z$ stay in the compression, and \eqref{eq:quad16} applies again to their result. Markov's inequality then places all $y_i=x_{l_i}/(\alpha d)$ in $[z-h-\eta,z+h+\eta]$ with probability tending to one for each fixed $\eta>0$.

More explicitly the exceptional probability is bounded by
\[
 (1+o(1))d\left(\frac{h+o(1)}{h+\eta}\right)^{2m}=o(1).
\]
This uses a fixed $\eta>0$ before taking the limit. Only the squared norm of a polynomial of degree at most $d-1+m$ is needed.

For $g=y$ the expectation equals $\sum_{j<d}b_j+o(1)$. In the basis $p_j$, $j<d$, the trace is that of the inverse sampled Gram matrix times the sampled matrix of $y$. Both matrices differ from their continuous counterparts by exponentially little in norm by \eqref{eq:quad16}, polarization and the bounded norm of $J$. The variance is at most $\Tr(Ky^2K)=O(d)$ by the same norm bound. Consequently
\[
 \frac1d\sum_i y_i\ \longrightarrow -\frac{(1/2+\gamma)\cos\phi}{\alpha\sin\phi}
 \quad\text{in probability}.
\]
Finally $h-z<1.9174$ and $-(1/2+\gamma)\cos\phi/(\alpha\sin\phi)<2.5516$. These bounds and the numerical inequalities above follow, for instance, by Taylor bounds with $3.14159265<\pi<3.14159266$. Taking $\eta=0.0003$ gives $l_d/d\ge 1.918-1.9174-\eta>0$ with probability tending to one. Conditioning on $l_d\ge0$ preserves the limit, and
\[
 \frac{|\lambda|}{d^2}=\frac Md+\frac1d\sum_i y_i-\frac{d-1}{2d}
 \ \longrightarrow\ 1.918-\frac{(1/2+\gamma)\cos\phi}{\alpha\sin\phi}-\frac12
 <3.97 .
\]
This proves \eqref{eq:goal16} and hence Theorem~\ref{thm:ports16} by Proposition~\ref{prop:cut16} and Lemma~\ref{lem:bank15}. The strict gap below $3.97$ absorbs the floor and the rounding of $M$. The continuous weight is used only for existence. No effective onset dimension is claimed. A finite search over sets of partitions uses integer inequalities alone.

\subsection{An inverse moment obstruction in two rounds}\label{sec:inverse16}

The first moment of the Bell score bounds the mean number of remaining candidates after the first record. Its inverse gives a complementary constraint. The product constraint bounds the weight near zero, which in turn constrains the shortest row of a port partition.

\begin{theorem}[A linear excess over the square]\label{thm:lower16}
For every $d\ge2$,
\[
 N_2(d)\ \ge\ d^2+\left\lceil\frac{2(d-1)}3\right\rceil .
\]
\end{theorem}
\begin{proof}
For any set of ports $P$ let $A_P=d\sum_{i\in P}\Phi_{RO_i}$, with spectator identities. Write $A$ for the full sum. Use a certificate of Lemma~\ref{lem:criterion14}, with $N=d^2+C$ ports. Regard its nonzero first branches as normalized states $X$ sampled with their trace weights. Denote their candidate sets by $P$, their sizes by $k$, and the complements by $H$. By \eqref{eq:score14} and the product mean,
\begin{equation}\label{eq:budget16}
 \mathbb E\Tr(X A_H)=(C+1-\mathbb E k)/d.
\end{equation}

\emph{Inverse moment.}
A selectable marginal on $RP$ is supported in the range of $A_P$, so the same is true for $X$ with spectator identities. It follows that the product mean is supported in the range of $A$. Denote the inverse on the support, extended by zero, by a superscript $+$. Since $A\succeq A_P$, inversion after adding $\epsilon I$ and then taking $\epsilon\downarrow0$ gives
\[
 \Tr(X A^+)\le\Tr(X A_P^+)\le 1/d .
\]
For the second inequality consider one Bell term of the selectable marginal. Twirl its $k-1$ spectators over permutations and collective unitaries, as the score is invariant under these permutations and the joint rotation including the Bell pair. For a fixed spectator shape $\mu$, the total weight including $R$ is $\mu$. The port shape $\beta=\mu+e_i$ occurs with probability $h_d(\beta)/(d h_d(\mu))$ since the added port alone is maximally mixed. The score eigenvalue is $d+\beta_i-i$ by Lemma~\ref{prop:finite15}. Writing $f_\eta$ for the dimension of the symmetric-group representation of shape $\eta$, the hook-length formula gives
\[
 \frac{h_d(\beta)}{h_d(\mu)(d+\beta_i-i)}
   =\frac{f_\beta}{k f_\mu}.
\]
Summing over admissible additions gives at most one by induction of the symmetric-group representation, which also allows a $(d+1)$st row. This proves the inverse bound.

\emph{The last row.}
Let $\lambda$ be distributed according to the full port shape in the product mean. Put $l_i=\lambda_i+d-i$. Conditional on $\lambda$, the score eigenvalues $l_i$ have weights
\[
 p_i=\frac1d\prod_{j\ne i}\frac{l_i-l_j-1}{l_i-l_j}.
\]
Indeed one can average the mean over rotations and permutations, and these are the dimension ratios for the dual one-box rule. Forbidden removals have zero weight, while $p_d>0$. Thus $\lambda_d\ge1$ almost surely by the support constraint. Taking residues gives
\[
 \prod_i\frac{z-l_i-1}{z-l_i}=1-d\sum_i\frac{p_i}{z-l_i}.
\]
At $z=0$ the inverse bound therefore implies
\begin{equation}\label{eq:prod16}
 \mathbb E\prod_i(1+1/l_i)\le2 .
\end{equation}
In each branch the shape $\nu$ of $H$ can be measured jointly with the full shape. Adding the $k$ ports one at a time gives $\lambda_d\le\nu_d+k$. On the $\nu$ sector, $A_H\succeq\nu_d I$ by the same spectral formula, including the empty complement with $\nu=0$. Hence by \eqref{eq:budget16},
\[
 1\le r:=\mathbb E\lambda_d
 \le \mathbb E k+(C+1-\mathbb E k)/d\le C+1 .
\]

\emph{Balancing the other rows.}
Write $a=(N-r)/(d-1)$. Jensen's inequality applied to the logarithm in \eqref{eq:prod16} and then to the convex function $x\mapsto\log(1+1/x)$ gives
\[
 2\ge\prod_i(1+1/\mathbb E l_i)
 \ge(1+1/r)\prod_{j=1}^{d-1}(1+1/(a+j))
 =(1+1/r)\frac{a+d}{a+1}.
\]
The middle inequality holds because the decreasing list $(\mathbb E l_i)_{i<d}$ majorizes $(a+d-i)_{i<d}$ by the ordering of the mean row lengths. Rearranging yields
\[
 (C+3d-2-r)(r-1)\ge 2(d-1)^2.
\]
If $C<2(d-1)/3$, the left side increases over $1\le r\le C+1$ and is at most $3(d-1)C$, a contradiction.
\end{proof}

\section{Discussion}
The two-round advantage depends on a choice made before the last measurement. A port that is returned in one branch may be measured in another. If all potential output ports must survive every branch, the combined measurement on its complement is subject to the one-round obstruction. This distinction also explains why the construction does not give perfect deterministic port-based teleportation with a receiver restricted to port selection.

The bounds leave open whether $N_2(d)/d^2$ converges and whether its lower limit is one. The partition test characterizes a sufficient construction using two disjoint sets. A lower bound for that construction alone would leave protocols with overlapping sets unresolved. Even for qubits, the optimal certificate here uses subsets of two different sizes. A further question is how small the auxiliary dimension can be at the optimal port count.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\paragraph{Data and code availability.}
All data for the finite certificates are given in the text. The source includes three optional Python checks after the end of the document. The first verifies the seven-port solution with integer matrices. The second checks the partition sums for $d=4,5$, tests the residue identity on small partitions and encloses the numerical constants in the lattice argument by interval arithmetic. The third verifies the spin table independently by Wigner recoupling with exact rational weights.


\begin{thebibliography}{99}
\small\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem{bennett} C. H. Bennett, G. Brassard, C. Cr\'epeau, R. Jozsa, A. Peres, and W. K. Wootters, Teleporting an unknown quantum state via dual classical and Einstein--Podolsky--Rosen channels, \emph{Phys. Rev. Lett.} \textbf{70}, 1895 (1993). \href{https://doi.org/10.1103/PhysRevLett.70.1895}{doi:10.1103/PhysRevLett.70.1895}.
\bibitem{ih9} S. Ishizaka and T. Hiroshima, Asymptotic teleportation scheme as a universal programmable quantum processor, \emph{Phys. Rev. Lett.} \textbf{101}, 240501 (2008). \href{https://doi.org/10.1103/PhysRevLett.101.240501}{doi:10.1103/PhysRevLett.101.240501}.
\bibitem{ih09} S. Ishizaka and T. Hiroshima, Quantum teleportation scheme by selecting one of multiple output ports, \emph{Phys. Rev. A} \textbf{79}, 042306 (2009). \href{https://doi.org/10.1103/PhysRevA.79.042306}{doi:10.1103/PhysRevA.79.042306}.
\bibitem{stud} M. Studzi\'nski, S. Strelchuk, M. Mozrzymas, and M. Horodecki, Port-based teleportation in arbitrary dimension, \emph{Sci. Rep.} \textbf{7}, 10871 (2017). \href{https://doi.org/10.1038/s41598-017-10051-4}{doi:10.1038/s41598-017-10051-4}.
\bibitem{optpbt9} M. Mozrzymas, M. Studzi\'nski, S. Strelchuk and M. Horodecki, Optimal port-based teleportation, \emph{New J. Phys.} \textbf{20}, 053006 (2018). \href{https://doi.org/10.1088/1367-2630/aab8e7}{doi:10.1088/1367-2630/aab8e7}.
\bibitem{christandl13} M. Christandl, F. Leditzky, C. Majenz, G. Smith, F. Speelman, and M. Walter, Asymptotic performance of port-based teleportation, \emph{Commun. Math. Phys.} \textbf{381}, 379--451 (2021). \href{https://doi.org/10.1007/s00220-020-03884-0}{doi:10.1007/s00220-020-03884-0}.
\bibitem{gc} D. Gottesman and I. L. Chuang, Demonstrating the viability of universal quantum computation using teleportation and single-qubit operations, \emph{Nature} \textbf{402}, 390--393 (1999). \href{https://doi.org/10.1038/46503}{doi:10.1038/46503}.
\bibitem{rb} R. Raussendorf and H. J. Briegel, A one-way quantum computer, \emph{Phys. Rev. Lett.} \textbf{86}, 5188 (2001). \href{https://doi.org/10.1103/PhysRevLett.86.5188}{doi:10.1103/PhysRevLett.86.5188}.
\bibitem{nielsen} M. A. Nielsen, Quantum computation by measurement and quantum memory, \emph{Phys. Lett. A} \textbf{308}, 96--100 (2003). \href{https://doi.org/10.1016/S0375-9601(02)01803-0}{doi:10.1016/S0375-9601(02)01803-0}.
\bibitem{leung} D. W. Leung, Two-qubit projective measurements are universal for quantum computation (2001). \href{https://arxiv.org/abs/quant-ph/0111122}{arXiv:quant-ph/0111122}.
\bibitem{wills} A. Wills, M.-H. Hsieh, and S. Strelchuk, Efficient algorithms for all port-based teleportation protocols, \emph{PRX Quantum} \textbf{5}, 030354 (2024). \href{https://doi.org/10.1103/PRXQuantum.5.030354}{doi:10.1103/PRXQuantum.5.030354}.
\bibitem{grinko} D. Grinko, A. Burchardt, and M. Ozols, Efficient quantum circuits for port-based teleportation (2023). \href{https://arxiv.org/abs/2312.03188}{arXiv:2312.03188}.
\bibitem{pitalua} D. Pital\'ua-Garc\'ia, Deduction of an upper bound on the success probability of port-based teleportation from the no-cloning theorem and the no-signaling principle, \emph{Phys. Rev. A} \textbf{87}, 040303(R) (2013). \href{https://doi.org/10.1103/PhysRevA.87.040303}{doi:10.1103/PhysRevA.87.040303}.
\bibitem{kim} H. E. Kim and K. Jeong, Asymptotic teleportation scheme bridging between standard and port-based teleportation, \emph{Quantum Sci. Technol.} \textbf{9}, 045014 (2024). \href{https://doi.org/10.1088/2058-9565/ad617e}{doi:10.1088/2058-9565/ad617e}.
\bibitem{kopszak} P. Kopszak, D. Grinko, A. Burchardt, M. Ozols, M. Studzi\'nski, and M. Mozrzymas, Entanglement recycling in two-step port-based teleportation, \emph{IEEE Trans. Inf. Theory} \textbf{72}, 2343--2357 (2026). \href{https://doi.org/10.1109/TIT.2026.3656762}{doi:10.1109/TIT.2026.3656762}.
\bibitem{recycle} S. Strelchuk, M. Horodecki, and J. Oppenheim, Generalized teleportation and entanglement recycling (2012). \href{https://arxiv.org/abs/1209.2683}{arXiv:1209.2683}.
\bibitem{multi} M. Mozrzymas, M. Studzi\'nski, and P. Kopszak, Optimal multi-port-based teleportation schemes (2020). \href{https://arxiv.org/abs/2011.09256}{arXiv:2011.09256}.
\bibitem{pbsp} G. Muguruza and F. Speelman, Port-based state preparation and applications (2024). \href{https://arxiv.org/abs/2402.18356}{arXiv:2402.18356}.
\bibitem{fortescue} B. Fortescue and H.-K. Lo, Random bipartite entanglement from W and W-like states, \emph{Phys. Rev. Lett.} \textbf{98}, 260501 (2007). \href{https://doi.org/10.1103/PhysRevLett.98.260501}{doi:10.1103/PhysRevLett.98.260501}.
\bibitem{morimae} T. Morimae, Measurement-based quantum computation cannot avoid byproducts, \href{https://arxiv.org/abs/1208.5714}{arXiv:1208.5714} (2012).
\bibitem{zhang} Y. Zhang, \href{https://yuxuanzhang1995.github.io/assets/pdf/agentic/pbt-crossover.pdf}{The high-dimensional crossover of optimized port-based teleportation}, working manuscript (24 September 2026).
\bibitem{choi} M.-D. Choi, Completely positive linear maps on complex matrices, \emph{Linear Algebra Appl.} \textbf{10}, 285--290 (1975). \href{https://doi.org/10.1016/0024-3795(75)90075-0}{doi:10.1016/0024-3795(75)90075-0}.
\bibitem{comb} G. Chiribella, G. M. D'Ariano, and P. Perinotti, Theoretical framework for quantum networks, \emph{Phys. Rev. A} \textbf{80}, 022339 (2009). \href{https://doi.org/10.1103/PhysRevA.80.022339}{doi:10.1103/PhysRevA.80.022339}.
\bibitem{hjw14} L. P. Hughston, R. Jozsa, and W. K. Wootters, A complete classification of quantum ensembles having a given density matrix, \emph{Phys. Lett. A} \textbf{183}, 14--18 (1993). \href{https://doi.org/10.1016/0375-9601(93)90880-9}{doi:10.1016/0375-9601(93)90880-9}.
\bibitem{nc14} M. A. Nielsen and I. L. Chuang, Programmable quantum gate arrays, \emph{Phys. Rev. Lett.} \textbf{79}, 321--324 (1997). \href{https://doi.org/10.1103/PhysRevLett.79.321}{doi:10.1103/PhysRevLett.79.321}.
\bibitem{schur14} D. Bacon, I. L. Chuang, and A. W. Harrow, The quantum Schur transform. I. Efficient qudit circuits, \href{https://arxiv.org/abs/quant-ph/0601001}{arXiv:quant-ph/0601001} (2006).
\bibitem{wigner} NIST Digital Library of Mathematical Functions, \href{https://dlmf.nist.gov/34.4}{Sec.~34.4, definition of the $6j$ symbol} and \href{https://dlmf.nist.gov/34.12}{Sec.~34.12, physical applications}.
\bibitem{fh15} W. Fulton and J. Harris, \emph{Representation Theory: A First Course}, Graduate Texts in Mathematics 129, Springer, New York (1991). \href{https://doi.org/10.1007/978-1-4612-0979-9}{doi:10.1007/978-1-4612-0979-9}.
\bibitem{frob} M. Mozrzymas, M. Horodecki, and M. Studzi\'nski, From port-based teleportation to Frobenius reciprocity theorem: partially reduced irreducible representations and their applications (2023). \href{https://arxiv.org/abs/2310.16423}{arXiv:2310.16423}.
\bibitem{picard} J.-C. Picard, Maximal closure of a graph and applications to combinatorial problems, \emph{Management Sci.} \textbf{22}, 1268--1272 (1976). \href{https://doi.org/10.1287/mnsc.22.11.1268}{doi:10.1287/mnsc.22.11.1268}.
\bibitem{dlmf16} NIST Digital Library of Mathematical Functions, Meixner--Pollaczek recurrence and generating function, \href{https://dlmf.nist.gov/18.22.E8}{Eq.~18.22.8} and \href{https://dlmf.nist.gov/18.23.E7}{Eq.~18.23.7}.
\bibitem{johansson} K. Johansson, \href{https://annals.math.princeton.edu/2001/153-1/p05}{Discrete orthogonal polynomial ensembles and the Plancherel measure}, \emph{Ann. of Math.} \textbf{153}, 259--296 (2001).
\bibitem{konig} W. K\"onig, Orthogonal polynomial ensembles in probability theory (2004). \href{https://arxiv.org/abs/math/0403090}{arXiv:math/0403090}.

\end{thebibliography}
\end{document}